\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[2]{\lVert #1\rVert_{#2}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\title{Joint fluctuations of the upper and lower hull lengths of a random walk}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Consider a random walk whose increments are independent and identically
distributed with mean zero and variance $\sigma^2\in(0,\infty)$. We prove a joint
central limit theorem for the lengths of the least concave majorant
and greatest convex minorant of its graph. After a common deterministic
centring and division by $\sigma^2\sqrt{\log n}$, the lengths converge
to a Gaussian pair with marginal variances $3/4$ and negative covariance.
The proof separates the contributions of the two endpoints. Near each
endpoint, supporting lines of opposite slopes lead to maxima of the
same walk with opposite signs. For a slope of magnitude $\sigma e^{-s}$,
the relevant increments have indices whose logarithms lie near $2s$.
This localisation yields a joint central limit theorem by independent
blocks. We evaluate the limiting covariance by integrating
Doob's Brownian wedge formula. If the increments have a finite third
absolute moment, the covariance matrices converge and the perimeter
variance is asymptotic to $c_P\sigma^4\log n$, where
$c_P=0.609649435511\ldots$. We give finite-variance examples in which
the perimeter variance grows at least polynomially.
\end{abstract}



\section{Introduction}

Let $S_0=0$ and $S_k=\sum_{i=1}^k X_i$, where the $X_i$ are independent
copies of $X$ with $\E X=0$ and $0<\sigma^2=\E X^2<\infty$.
Join the points $(k,S_k)$, $0\le k\le n$, by line segments. Write
$U_n,D_n$ for the Euclidean lengths of the graphs of the least concave
majorant and greatest convex minorant, respectively. Their sum $P_n$
is the hull perimeter, counting a segment twice in the degenerate case.

A half-turn about the midpoint of the chord joining the endpoints exchanges the
boundaries and reverses the order of the increments. Thus the lengths
have the same law.
The cycle representation of a single boundary \cite{AP} gives little
information about their dependence. Alsmeyer, Kabluchko, Marynych and
Vysotsky proved the marginal central limit theorem and asked whether
the lengths converge jointly \cite[Theorem~1.1 and Remark~1.4]{AKMV}.
We answer this question by varying the slopes of supporting lines to
both boundaries of the same path.

With natural logarithms, put
\[
 v_j=\Var(X\ind_{\{|X|\le\sqrt j\}}),\qquad
 b_n=n+\frac12\sum_{j=1}^n\frac{v_j}{j},
\]
\begin{equation}\label{constant}
\begin{aligned}
 \kappa&=-\frac{\log 2}{2}+\frac12\sum_{k=2}^\infty
 \left(\frac1{k^2}\log\frac{k^2}{k^2-1}-\frac1{k^2(k-1)^2}\right),\\
 K&=\begin{pmatrix}3/4&\kappa\\\kappa&3/4\end{pmatrix},
 \qquad c_P=\frac32+2\kappa=0.609649435511\ldots .
\end{aligned}
\end{equation}

\begin{theorem}\label{joint}
Under the above assumptions,
\[
 W_n=\frac{(U_n-b_n,D_n-b_n)^{\mathsf T}}{\sigma^2\sqrt{\log n}}
 \ \Longrightarrow\ \mathcal N_2(0,K).
\]
In particular, $(P_n-2b_n)/(\sigma^2\sqrt{\log n})$ converges in law
to $\mathcal N(0,c_P)$. If $\E|X|^3<\infty$, then
\[
 \Cov(W_n)\longrightarrow K,\qquad
 \Var P_n\sim c_P\sigma^4\log n .
\]
\end{theorem}

For the planar walk with steps $(1,X_i)$ the projection on the drift
direction is deterministic. McRedmond and Wade \cite[Conjecture~1.13]{MW}
conjectured a finite positive limit for $\Var P_n/\log n$ in this
setting. Under a third moment assumption the theorem sharpens the
upper bound of \cite[Corollary~1.6]{AKMV}. Proposition~\ref{heavy}
shows that finite variance alone does not suffice.

\section{Supporting lines near the endpoints}

For a path $z$ starting at zero, $\eps=\pm1$ and $a\ge0$, set
\[
 H_l^\eps(z,a)=\max_{0\le k\le l}(\eps z_k-ak),\quad
 F_l^\eps(z)=\int_0^\infty H_l^\eps(z,a)w(a)\dd a,\quad
 w(a)=(1+a^2)^{-3/2}.
\]
Write $F_l=(F_l^+,F_l^-)^{\mathsf T}$ and let $J$ swap coordinates.
Put $R_k=S_n-S_{n-k}$ and $m=\lfloor n/2\rfloor$ for $n\ge2$.

\begin{lemma}\label{ends}
We have
\[
 (U_n-n,D_n-n)^{\mathsf T}=F_n(S)+JF_n(R)
 =F_m(S)+JF_m(R)+O_{L^1}(1).
\]
The paths $S$ and $R$ up to time $m$ are independent and identically distributed.
\end{lemma}

\begin{proof}
The upper hull is the least concave majorant since every concave
majorant has a convex hypograph containing the vertices. A linear
functional has the same maximum on the vertices and their convex hull. For upper faces of widths $l_i$ and decreasing slopes
$p_i$, the total increase up to the tilted maximum is therefore
$H_n^+(S,a)=\sum_i l_i(p_i-a)_+$. Since
\[
 \int_0^\infty(p-a)_+w(a)\dd a=\sqrt{1+(p_+)^2}-1,
\]
$F_n^+(S)$ gives the excess over horizontal length on positive slopes.
Reading backwards from the last vertex gives $-R$, with upper slopes
$-p_i$ in reverse order, accounting for negative slopes. Height
reflection gives the lower boundary identity.

For $M=\max_{k\le n}|S_k|$, cutting at $m$ decreases either maximum
by at most $(M-am)_+$. Its integral is bounded by $M^2/(2m)$, of
mean at most $2n\sigma^2/m$ by Doob's inequality. Reversal gives the
same estimate for $R$. The retained sets of increments are disjoint.
\end{proof}

Consider one infinite walk. Put $Z_i=X_i/\sigma$ and
$Q_k=\sum_{i\le k}Z_i\ind_{\{|Z_i|\le\sqrt i\}}$, with $Q_0=0$.
Since $\sum_i\Prob(Z_i^2>i)\le1$, Borel--Cantelli gives
\[
 A_0=\sum_i |Z_i|\ind_{\{|Z_i|>\sqrt i\}}<\infty\quad\text{a.s.}
\]
Thus $\sup_k|S_k/\sigma-Q_k|\le A_0$ and, since $\int_0^\infty w=1$,
$|F_m^\eps(S)-F_m^\eps(\sigma Q)|\le\sigma A_0$ for every $m$.

For a slope of magnitude $\sigma e^{-s}$ the penalty balances the
typical fluctuation at time $e^{2s}$. For $s\ge0$ write $b=e^{-s}$ and
\[
 Y^\eps(s)=b\sup_{k\ge0}(\eps Q_k-bk),\qquad
 Y(s)=(Y^+(s),Y^-(s))^{\mathsf T}.
\]
Write $Y_l$ for the restriction to $k\le l$. Since $Q_k/k\to0$
almost surely by the strong law, on compact $s$-intervals the suprema
reduce to finite maxima. We use Euclidean $L^p$ norms.

\begin{lemma}\label{local}
Uniformly in $s\ge0$,
\begin{equation}\label{tail}
 \norm{Y(s)}4\le C,\qquad
 \norm{Y(s)-Y_l(s)}4\le Ce^s/\sqrt l\quad(l\ge e^{2s}).
\end{equation}
For $r\ge0$ put $d=\lfloor e^{2(s-r)}\rfloor$,
$u=\lceil e^{2(s+r)}\rceil$. There is an approximation $Y_r^*(s)$
using only increments $d<i\le u$ with
$\norm{Y(s)-Y_r^*(s)}4\le Ce^{-r}$.
\end{lemma}

\begin{proof}
First, $M_l=\max_{k\le l}|Q_k|$ satisfies $\norm{M_l}{12}\le C\sqrt l$.
Indeed, the absolute values of the increment means are bounded by
$\E[|Z_i|\ind_{\{|Z_i|>\sqrt i\}}]\le i^{-1/2}$, summing to at most
$2\sqrt l$. The centred increments have variance at most one and
absolute value at most $2\sqrt l$ through time $l$. In the twelfth
moment of their sum, each surviving index occurs at least twice.
Using the variance bound for two factors per index, terms with $h$
distinct indices contribute at most $Cl^h(2\sqrt l)^{12-2h}=O(l^6)$.
Apply Doob's maximal inequality and restore the means.

On $L<k\le2L$ the positive part of either scaled objective is bounded by
$b(M_{2L}-bL)_+$, with fourth moment at most
\[
 b^4\E M_{2L}^{12}/(bL)^8\le C(b\sqrt L)^{-4}.
\]
As $k=0$ gives zero, summing fourth norms for $L=2^j l$, $j\ge0$,
bounds the omitted maximum. Taking $l=\lceil b^{-2}\rceil$ and
bounding the initial maxima by $bM_l$ proves \eqref{tail}.
In $Y_u(s)$ replace $Q_k$ by $Q_k-Q_{\min(k,d)}$ to obtain $Y_r^*(s)$.
The change per coordinate is at most $bM_d$, of fourth norm at most
$Ce^{-r}$. Apply \eqref{tail} at $u$.
\end{proof}

With $\lambda_m=\frac12\log m$ we obtain
\begin{equation}\label{slope}
 F_m(S)=\sigma^2\int_0^{\lambda_m}Y(s)\dd s+O_{\Prob}(1).
\end{equation}
Indeed, after the tight truncation error, slopes $a>\sigma$ contribute
at most $\sigma Y^\eps(0)$ per coordinate. For $0<a\le\sigma$ substitute
$a=\sigma e^{-s}$ to get integrand $\sigma^2Y_m(s)w(\sigma e^{-s})$.
Beyond $\lambda_m$ use $Y_m^\eps(s)\le e^{-s}M_m$ and $\E M_m\le C\sqrt m$.
On $[0,\lambda_m]$, dropping the weight and extending the horizon
cost at most
\[
 C\int_0^{\lambda_m}(e^{-2s}+e^s/\sqrt m)\dd s=O(1)
\]
in $L^1$ by $1-w(a)\le3a^2/2$ and \eqref{tail}.

\section{The Gaussian limit}

For a single standard Brownian motion $B$ and $a>0$, $h\in\R$, set
\[
 M_a^\eps=\sup_{t\ge0}(\eps B_t-at),\qquad
 V^\eps(h)=e^{-h}M_{e^{-h}}^\eps,\qquad
 C_{\eps\eta}(h)=\Cov(V^\eps(0),V^\eta(h)).
\]
The maxima are finite since $B_t/t\to0$ almost surely. The vector
$V=(V^+,V^-)^{\mathsf T}$ is stationary, since replacing $B_t$ by
$e^{-c}B_{e^{2c}t}$ replaces $V(h)$ by $V(h+c)$.

\begin{proposition}\label{blocks}
As $L\to\infty$,
\[
 I_L=\frac1{\sqrt L}\int_0^L(Y(s)-\E Y(s))\dd s
 \ \Longrightarrow\ \mathcal N_2(0,\Gamma),\qquad
 \Gamma_{\eps\eta}=\int_{\R} C_{\eps\eta}(h)\dd h .
\]
The integrals converge absolutely and $\Cov(I_L)\to\Gamma$.
\end{proposition}

\begin{proof}
For each fixed $h\in\R$,
\begin{equation}\label{lag}
 (Y(s),Y(s+h))\ \Longrightarrow\ (V(0),V(h))\quad(s\to\infty).
\end{equation}
Indeed, for $N=e^{2s}$ interpolate $Q_k/\sqrt N$ at $k/N$. On compact
intervals this converges in law in the uniform topology to $B$ by
Donsker's theorem and the error $A_0/\sqrt N$ relative to the standardised
walk. For nonintegral $N$, rescale time and height from $\lfloor N\rfloor$
by factors tending to one. Apply, jointly for $c=0,h$ and both signs,
the continuous maps
\[
 f\longmapsto e^{-c}\sup_{0\le t\le H}(\eps f(t)-e^{-c}t).
\]
Rounding $H$ down to the mesh costs $o_{\Prob}(1)$ by tightness.
The maxima then occur at grid points, giving $Y_{\lfloor HN\rfloor}^\eps(s+c)$.
For $H>2\max(1,e^{2h})$ the omitted part has fourth norm at most
$Ce^c/\sqrt H$ by \eqref{tail} for large $s$. Let $H\to\infty$ to
obtain \eqref{lag}.

Put $c_{\eps\eta}(s,t)=\Cov(Y^\eps(s),Y^\eta(t))$. By \eqref{tail}
the products in \eqref{lag} are uniformly integrable, so
$c_{\eps\eta}(s,s+h)\to C_{\eps\eta}(h)$. Moreover,
\begin{equation}\label{decay}
 |c_{\eps\eta}(s,t)|\le Ce^{-|t-s|/3}.
\end{equation}
For $|t-s|\ge3$ take $r=|t-s|/3$ in Lemma~\ref{local}.
Before rounding, the later lower cutoff is at least $e^2$ times the
earlier upper cutoff, itself at least one. Thus the approximations use
disjoint increments. Subtract their zero covariance and apply
Cauchy--Schwarz and Lemma~\ref{local}. For smaller gaps use \eqref{tail}.

By Fubini's theorem,
\[
 \Cov(I_L)_{\eps\eta}
 =\int_{\R}\frac1L\int_{[0,L]\cap[-h,L-h]}
 c_{\eps\eta}(s,s+h)\dd s\dd h .
\]
Ces\`aro convergence at each lag and domination by \eqref{decay}
give the covariance assertion. The same bound integrated over $E^2$
gives, for measurable $E\subset[0,L]$,
\[
 \E\left|\int_E(Y(s)-\E Y(s))\dd s\right|^2\le C|E|.
\]

Take $r=2\log L$, $p=L^{1/4}$, $g=2r+2$. Keep all full intervals
$[j(p+g),j(p+g)+p]$ in $[0,L]$, $j\ge0$. The gaps and remainder
have total length $O(Lg/p+p+g)=o(L)$, hence contribute $o(1)$ to
$I_L$ in $L^2$. Replacing $Y$ by $Y_r^*$ on these blocks, centring
each by its own mean, costs at most $C\sqrt L e^{-r}=o(1)$ in the
same norm. The cutoffs increase with $s$, and across each gap the
unrounded lower cutoff exceeds the preceding upper cutoff by a factor
$e^{2(g-2r)}=e^4$. Thus the block integrals are independent.

For any fixed linear combination, each centred block integral has
fourth norm $O(p)$ by Minkowski's inequality and Lemma~\ref{local}.
After normalisation the fourth moments sum to
$O((L/p+1)p^4/L^2)=o(1)$. By the $L^2$ comparisons the total variance
tends to the corresponding quadratic form of $\Gamma$. Apply Lyapunov's
theorem for a positive limit and $L^2$ convergence for a zero limit.
The Cram\'er--Wold device finishes the proof.
\end{proof}

Extend the retained paths independently beyond $m$, giving independent
copies $Y_1,Y_2$. By Lemma~\ref{ends} and \eqref{slope},
\[
 (U_n-n,D_n-n)^{\mathsf T}
 =\sigma^2\int_0^{\lambda_m}(Y_1(s)+JY_2(s))\dd s+O_{\Prob}(1).
\]
Both truncation bounds have the same fixed law for all $n$. Define
$q_n=n+\sigma^2\int_0^{\lambda_m}\E(Y^+(s)+Y^-(s))\dd s$.
By Brownian sign symmetry $J\Gamma J^{\mathsf T}=\Gamma$. Since
$\lambda_m/\log n\to1/2$, Proposition~\ref{blocks} gives
\[
 \frac{(U_n-q_n,D_n-q_n)^{\mathsf T}}{\sigma^2\sqrt{\log n}}
 \ \Longrightarrow\ \mathcal N_2(0,\Gamma).
\]

By \cite[Theorem~1.1]{AKMV}, for $L_n=D_n$ and hence also for $U_n$,
\begin{equation}\label{marginal}
 T_n=\frac{L_n-b_n}{\sigma^2\sqrt{\log n}}
 \ \Longrightarrow\ \mathcal N(0,3/4).
\end{equation}
Tightness under both centrings bounds the deterministic shifts
$(q_n-b_n)/(\sigma^2\sqrt{\log n})$. At any subsequential limit $d$
of the shifts, $\mathcal N(d,\Gamma_{++})=\mathcal N(0,3/4)$.
Thus the shifts vanish, both diagonal entries equal $3/4$ by symmetry,
and $W_n\Rightarrow\mathcal N_2(0,\Gamma)$.

\begin{lemma}\label{moments}
If $\E|X|^3<\infty$, then $(T_n^2)_{n\ge2}$ is uniformly integrable.
\end{lemma}

\begin{proof}
The tight error in \eqref{slope} need not control second moments.
We instead use the variance theorem for the original lengths. By
\cite[Theorem~1.5, (9)]{AKMV}, $\Var L_n\sim(3\sigma^4/4)\log n$,
so $\Var T_n\to3/4$. Choose $A$ with $\Prob(|T_n|\le A)\ge1/2$
for all $n$, using \eqref{marginal}. Then
\[
 \tfrac12(|\E T_n|-A)_+^2\le\Var T_n.
\]
Hence the means are bounded and $\sup_n\E T_n^2<\infty$. This gives
uniform integrability of $T_n$, so $\E T_n\to0$ by \eqref{marginal}.
Consequently $\E T_n^2\to3/4$. For $Z\sim\mathcal N(0,3/4)$,
subtracting the expectations of $T_n^2\wedge R$ now gives
\[
 \lim_{n\to\infty}\E(T_n^2-R)_+=\E(Z^2-R)_+\to0\quad(R\to\infty).
\]
Since $x\ind_{\{x>2R\}}\le2(x-R)_+$ and any finite initial family is
uniformly integrable, the claim follows.
\end{proof}

\section{Evaluation of the Brownian covariance}

\begin{proposition}\label{cross}
$\Gamma_{+-}=\Gamma_{-+}=\kappa$.
\end{proposition}

\begin{proof}
Put $a=e^{-h}$ in Proposition~\ref{blocks}. The factor $a$ in
$V^-(h)$ cancels the Jacobian, giving
\begin{equation}\label{integral}
 \Gamma_{+-}=\int_0^\infty\Cov(M_1^+,M_a^-)\dd a .
\end{equation}
Write $F_a(x,y)=\Prob(M_1^+\le x,M_a^-\le y)$. For $c,z>0$,
$\Prob(M_c^\eps\ge z)=e^{-2cz}$ by stopping
$\exp(2c(\eps B_t-ct))$ at the first hit of $z$ by the drifted path
or at time $t$ and using bounded convergence as $t\to\infty$.
Integration of the joint tail minus the product of tails gives
\[
 \Cov(M_1^+,M_a^-)=\int_0^\infty\!\int_0^\infty
 [F_a(x,y)-(1-e^{-2x})(1-e^{-2ay})]\dd x\dd y .
\]
Both tails are integrable here by Cauchy--Schwarz and the marginal laws.

For $x,y>0$ the wedge is $-y-at\le B_t\le x+t$ for all $t\ge0$.
Doob's formula \cite[(4.3)]{Doob}, in the parametrisation of \cite[(3)]{YD}
with $(a_1,b_1,a_2,b_2)=(a,y,1,x)$, reads
\[
 F_a(x,y)=1+\sum_{k\ge1}
 (e^{-2\gamma_k}+e^{-2\delta_k}-e^{-2\alpha_k}-e^{-2\beta_k}),
\]
where
\begin{align*}
 \alpha_k&=(kx+(k-1)y)(k+(k-1)a),\\
 \beta_k&=((k-1)x+ky)(k-1+ka),\\
 \gamma_k&=k\{[k+(k+1)a]x+[k-1+ka]y\},\\
 \delta_k&=k\{[k+(k-1)a]x+[k+1+ka]y\}.
\end{align*}
Cancel the constant and the terms with $\alpha_1=x$, $\beta_1=ay$ before
integrating. The product leaves $-e^{-2(x+ay)}$.

Each remaining exponential $e^{-2(cx+dy)}$ has $c,d>0$ and integral
$1/(4cd)$. The terms with $\gamma_1,\delta_1$ together with the product give
\[
 \frac14\left(\frac1{a(1+2a)}+\frac1{a+2}-\frac1a\right)
 =\frac14\left(\frac1{a+2}-\frac2{1+2a}\right).
\]
The three terms on the left have divergent integrals separately.
Their sum is absolutely integrable. Its integral is
$\tfrac14[\log((a+2)/(1+2a))]_0^\infty=-\tfrac12\log 2$.

For $k\ge2$ the integrals for $\gamma_k,\beta_k$, respectively, are
\[
 H_k(a)=\frac1{4k^2[k+(k+1)a][k-1+ka]},\qquad
 G_k(a)=\frac1{4k(k-1)[k-1+ka]^2}.
\]
Those for $\delta_k,\alpha_k$ are $a^{-2}H_k(1/a),a^{-2}G_k(1/a)$.
All four are $O_a(k^{-4})$, justifying termwise integration in $x,y$.
By $a\mapsto1/a$ the two integrals in each pair agree. Hence
\begin{align*}
 2\int_0^\infty H_k(a)\dd a
 &=\frac1{2k^2}\left[\log\frac{k-1+ka}{k+(k+1)a}\right]_0^\infty
 =\frac1{2k^2}\log\frac{k^2}{k^2-1},\\
 2\int_0^\infty G_k(a)\dd a
 &=\frac1{2k(k-1)}\left[\frac{-1}{k(k-1+ka)}\right]_0^\infty
 =\frac1{2k^2(k-1)^2}.
\end{align*}
Both sequences are summable. Thus we may integrate the remaining
series absolutely in $a$. Subtracting the second line from the first
and including the exceptional terms in \eqref{integral} gives
\eqref{constant}. Symmetry gives the other entry.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{joint}]
Proposition~\ref{cross} identifies $\Gamma=K$. Under the third moment
condition Lemma~\ref{moments} and
$2|W_{n,1}W_{n,2}|\le W_{n,1}^2+W_{n,2}^2$ give uniform integrability
of the mixed products as well. Hence the means tend to zero and all
second moments converge to the entries of $K$. In particular,
\[
 \frac{\Var P_n}{\sigma^4\log n}=(1,1)\Cov(W_n)(1,1)^{\mathsf T}\to c_P.
\]
The perimeter limit in law follows by adding the coordinates.

For $k\ge2$,
$0<\log(k^2/(k^2-1))<1/(k^2-1)<1/(k-1)^2$.
Thus $\kappa<0$ and the tail in $c_P$ after $N$ lies between
$-4/(3N^3)$ and zero by comparison with $\sum_{k>N}4/k^4$.
Taking $N=2$ gives $c_P>3/2-1-1/4-1/6>0$, so $K$ is positive definite.
For $N=20\,000$ one obtains
\[
 0.60964943551106<c_P<0.60964943551124.
\]
To reproduce the bounds, integrate the geometric series to get, for
$1\le x\le2$ and $u=(x-1)/(x+1)$,
\[
 0\le\log x-2\sum_{j=0}^{19}\frac{u^{2j+1}}{2j+1}
 \le\frac{2u^{41}}{41(1-u^2)}.
\]
Round rational terms outwards to multiples of $10^{-24}$, also after
division by $k^2$, and subtract $4/(3N^3)$ at the lower end only.
\end{proof}

\section{Large increments and the perimeter}

\begin{proposition}\label{heavy}
For some $c>0$ and all sufficiently large $n$,
$\Var P_n\ge cn^3\Prob(|X|>2n)$.
\end{proposition}

\begin{proof}
By \cite[Theorem~1.5, (6)]{AKMV}, $\E P_n=2n+O(\log n)$.
Both lengths dominate the endpoint distance. Thus on $|S_n|>n$,
$P_n\ge2\sqrt2\,n$, exceeding its mean by at least $(\sqrt2-1)n$
for large $n$. Put $p_n=\Prob(|X|>2n)$. Require $|X_i|>2n$,
all other steps of magnitude at most $2n$, and $|S_n-X_i|\le n$.
These events are disjoint over $i$ and imply $|S_n|>n$. Independence,
a union bound and Chebyshev's inequality give
\[
 \Prob(|S_n|>n)\ge np_n
 \left(1-(n-1)p_n-\frac{(n-1)\sigma^2}{n^2}\right).
\]
Since $p_n\le\sigma^2/(4n^2)$, the bracket tends to one. Restricting
the centred second moment to this event proves the bound.
\end{proof}

For symmetric $X$ with $\Prob(|X|>t)=t^{-\alpha}$ for $t\ge1$ and
$2<\alpha<3$, the variance is finite, yet the lower bound is a positive
constant times $n^{3-\alpha}$. Thus $\Var P_n/\log n\to\infty$ even
though the perimeter central limit theorem holds.

\section*{Statements and Declarations}
\noindent\textbf{Data availability.} No datasets were generated or analysed.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}